\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[skip=0.75\baselineskip,indent=0pt]{parskip}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,56,164}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={A Divisibility Problem of Erdős on Consecutive Integers},pdfauthor={Samuel Korsky}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\title{A Divisibility Problem of Erd\H{o}s on Consecutive Integers}
\author{Samuel Korsky}
\date{December 2, 2026}

\begin{document}
{\setlength{\parskip}{0pt}\maketitle}

\smallskip

\begin{abstract}
\noindent Erd\H{o}s asked how far a block of consecutive integers must extend before one term divides the product of the others. We prove that $O(n^{7/18})$ terms suffice for every starting point $n$. The proof refines a difference-of-squares construction of Erd\H{o}s and S\'ark\"ozy and gives the same exponent for the function $k(n)$ in Erd\H{o}s Problem~962.
\end{abstract}

\section{Introduction}

In 1963 Erd\H{o}s~\cite[Problem~15, p.~90]{erdos63} asked for an upper bound on the least positive integer $h=f(n)$ such that one of $n,n+1,\ldots,n+h$ divides the product of the others. He observed that $f(k!)=k$ and $f(n)>k$ for $n>k!$. Indeed, if $m=n+i$ works in $n,\ldots,n+k$, reducing the other terms modulo $m$ gives $m\mid i!(k-i)!\mid k!$. At $n=k!$ the first term itself works.

Erd\H{o}s also showed that $f(n)>\exp((\log n)^{1/2-\varepsilon})$ infinitely often for every $\varepsilon>0$. In 1971 he linked his proposed bound $f(n)\ll_\varepsilon n^\varepsilon$ to gaps between integers all of whose prime factors are at most $n^\varepsilon$~\cite[p.~412]{erdos71}. Guy includes the question in Section~B35~\cite[p.~132]{guy}.

\begin{theorem}\label{thm:main}
There is an absolute constant $C$ such that $f(n)\le Cn^{7/18}$ for all $n\ge1$.
\end{theorem}

In 1965 Erd\H{o}s~\cite[p.~183]{erdos65} asked a related question, recorded as Problem~962 in Bloom's \emph{Erd\H{o}s Problems}~\cite{bloom962}. Let $k(n)$ be the largest $\ell$ for which there is a positive integer $r\le n$ such that every term of $r+1,\ldots,r+\ell$ has a prime factor greater than $\ell$. Erd\H{o}s later conjectured~\cite[p.~273]{erdos76} that $\log k(n)\le(\log n)^{1/2+o(1)}$. Our theorem gives the following power bound.

\begin{corollary}\label{cor:962}
We have $k(n)\ll n^{7/18}$ for all $n\ge2$.
\end{corollary}

\begin{proof}
Take a block $r+1,\ldots,r+\ell$ attaining $\ell=k(n)$. A prime greater than $\ell$ divides at most one term of the block, so each term has a prime factor missing from the others. The same holds in every shorter initial block. Since $r\le n$, Theorem~\ref{thm:main} gives $k(n)\le f(r+1)\le C(n+1)^{7/18}$.
\end{proof}

In 1979 Erd\H{o}s and S\'ark\"ozy~\cite[Theorem~2]{erdossarkozy} proved that $k(n)<(16n)^{2/5}$ for all sufficiently large $n$. Their construction also gives $f(n)\ll n^{2/5}$. An online note of Plasma AI~\cite{plasma} records $k(n)\ll_\varepsilon n^{38/97+\varepsilon}$ using exponential sums over a family of multipliers. We improve upon that bound using an elementary refinement of the construction of Erd\H{o}s and S\'ark\"ozy.

\section{Proof of the upper bound}

The construction of Erd\H{o}s and S\'ark\"ozy starts with a positive integer $c$ and an integer $q\ge\sqrt{n/c}$. To bring $cq^2$ down towards $n$, take the largest integer $s\ge0$ for which $c(q^2-s^2)\ge n$. Then $s=\lfloor\sqrt{q^2-n/c}\rfloor$, and $m=c(q-s)(q+s)$ satisfies
\begin{equation}\label{eq:gap}
0\le m-n<c\big((s+1)^2-s^2\big)=c(2s+1).
\end{equation}
With $c=\lceil n^{1/5}\rceil$ and $q=\lceil\sqrt{n/c}\rceil$ we have $q\asymp n^{2/5}$ and $q^2-n/c\le2q$, so $s\ll n^{1/5}$. Both the gap in~\eqref{eq:gap} and the three factors of $m$ are then $O(n^{2/5})$. Taking $c$ larger makes $q$ smaller, but it also increases the cost of each step in~\eqref{eq:gap}. We can afford the larger multiplier if we choose it so that the first rounding already has a small error.

\begin{lemma}\label{lem:multiplier}
For every sufficiently large real $x$ there are positive integers $c\asymp x^{2/9}$ and $q$ such that
\[
0\le q-\sqrt{x/c}\ll x^{-1/18}.
\]
The implied constants are absolute.
\end{lemma}

\begin{proof}
Let $Q$ be a power of two, whose size we will choose below. We seek a quadratic $P(z)$ with integer coefficients that stays within a bounded distance above $Q\sqrt{x/z}$ on an interval of length $Q$. If $Q$ divides $P(c)$ at one integer $c$ in that interval, then $q=P(c)/Q$ lies within $O(1/Q)$ above $\sqrt{x/c}$. We will make $P$ take every residue modulo $Q$ by giving it leading coefficient $2$ and an odd linear coefficient.

To build the quadratic, subtract its leading term and write
\[
\phi(z)=Q\sqrt{x/z}-2z^2,\qquad t=\left(\frac{3Q\sqrt{x}}{16}\right)^{2/5}.
\]
We chose $t$ so that $\phi''(t)=0$. To its right $\phi$ is concave. More precisely, the mean value theorem gives, for $0\le h\le t$,
\[
-\phi''(t+h)=4\big(1-(1+h/t)^{-5/2}\big)\asymp h/t.
\]
Integrating yields $\phi'(t)-\phi'(t+h)\asymp h^2/t$. Let $b$ be the largest odd integer at most $\phi'(t)$. Since $\phi'(t)-b<2$, continuity gives a point $u\ge t$ with $u-t\ll\sqrt t$ and $\phi'(u)=b$.

Suppose $Q\le\sqrt t$. On $[u,u+Q]$ the bound on the second derivative gives $|\phi''(z)|\ll1/\sqrt t$. By concavity the tangent line at $u$ lies above $\phi$, and by Taylor's theorem the gap is $O(Q^2/\sqrt t)$ on the whole interval. To keep this error bounded, we balance $Q^2$ with $\sqrt t$. Since $t^{5/2}=3Q\sqrt x/16$, this means $Q^9\asymp\sqrt x$. Take the largest power of two $Q\le x^{1/18}$. Then $t\asymp Q^4$, so $Q\le\sqrt t$ and the tangent error is $O(1)$.

Rounding the intercept of the tangent line up to $d=\lceil\phi(u)-bu\rceil$ increases the error by less than one. Adding back $2z^2$ gives a quadratic $P(z)=2z^2+bz+d$ with
\begin{equation}\label{eq:quadratic}
0\le P(z)-Q\sqrt{x/z}\ll1\qquad(u\le z\le u+Q).
\end{equation}

For integers $j,k$ the difference factors as
\[
P(j)-P(k)=(j-k)(2j+2k+b).
\]
The second factor is odd, so $P(j)\equiv P(k)\pmod Q$ holds exactly when $j\equiv k\pmod Q$. Thus $P$ permutes the residue classes modulo $Q$. Among the $Q$ consecutive integers in $[u,u+Q)$ there is one $c$ with $P(c)\equiv0\pmod Q$. We have $c\asymp t\asymp x^{2/9}$, and dividing~\eqref{eq:quadratic} by $Q$ gives the assertion for $q=P(c)/Q$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Apply Lemma~\ref{lem:multiplier} with $x=n$. Then $q\asymp n^{7/18}$, and
\[
0\le q^2-n/c=\big(q-\sqrt{n/c}\big)\big(q+\sqrt{n/c}\big)\ll n^{-1/18}n^{7/18}=n^{1/3}.
\]
Hence $s\ll n^{1/6}$. By~\eqref{eq:gap}, the integer $m=c(q-s)(q+s)$ satisfies $0\le m-n\ll n^{2/9+1/6}=n^{7/18}$. Its three factors are positive since $s<q$, and their sum is $c+2q\ll n^{7/18}$.

Partition the $c+2q$ integers immediately following $m$ into three consecutive blocks of lengths $c$, $q-s$ and $q+s$. Each block contains a multiple of its length. The three chosen multiples are distinct, so their product is divisible by $c(q-s)(q+s)=m$. It follows that $f(n)\le(m-n)+c+2q\ll n^{7/18}$. Enlarging the constant covers the finitely many smaller $n$, since $n$ divides $2n$.
\end{proof}


\begin{thebibliography}{99}
\small
\setlength{\itemsep}{0.28\baselineskip}
\setlength{\parskip}{0pt}
\setlength{\parsep}{0pt}

\bibitem{erdos63} P. Erd\H{o}s, \href{https://combinatorica.hu/~p_erdos/1963-14.pdf\#page=10}{Quelques probl\`emes de th\'eorie des nombres}, \emph{Monographies de l'Enseignement Math\'ematique} \textbf{6} (1963), 81--135.

\bibitem{erdos71} P. Erd\H{o}s, \href{https://users.renyi.hu/~p_erdos/1971-23.pdf\#page=8}{Some problems in number theory}, in \emph{Computers in Number Theory}, Academic Press, London, 1971, 405--414.

\bibitem{guy} R. K. Guy, \href{https://doi.org/10.1007/978-0-387-26677-0}{\emph{Unsolved Problems in Number Theory}}, 3rd ed., Springer, New York, 2004.

\bibitem{erdos65} P. Erd\H{o}s, \href{https://renyi.hu/~p_erdos/1965-02.pdf\#page=3}{Extremal problems in number theory}, \emph{Proc. Sympos. Pure Math.} \textbf{8} (1965), 181--189.

\bibitem{bloom962} T. F. Bloom, Erd\H{o}s Problem \#962, \url{https://www.erdosproblems.com/962}, accessed December 2, 2026.

\bibitem{erdos76} P. Erd\H{o}s, \href{https://publi.math.unideb.hu/paper/3385/download/10_5486_PMD_1976_23_3-4_15.pdf\#page=3}{Problems and results on consecutive integers}, \emph{Publ. Math. Debrecen} \textbf{23} (1976), 271--282.

\bibitem{erdossarkozy} P. Erd\H{o}s and A. S\'ark\"ozy, \href{https://combinatorica.hu/~p_erdos/1979-15.pdf}{On the prime factors of $\binom{n}{k}$ and of consecutive integers}, \emph{Utilitas Math.} \textbf{16} (1979), 197--215.

\bibitem{plasma} Plasma AI, \href{https://erdosproblems.ai/wiki/research/smooth_integer_intervals/proof_sketch}{Smooth integers in every short block, exponent by exponent}, online research note.
\end{thebibliography}
\end{document}